\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.75in,centering,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,63,103}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A counterexample to the Ghioca--Tucker reformulation of dynamical Manin--Mumford},
 pdfauthor={Yutong Zhang and Yaoran Yang},
 pdfsubject={Arithmetic dynamics. Research draft, 15 December 2026}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\pre}{\mathrm{PrePer}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\sset}{\{+,-\}}
\newcommand{\LL}{\mathcal L}
\DeclareMathOperator{\ord}{ord}
\title[A counterexample to dynamical Manin--Mumford]{A counterexample to the Ghioca--Tucker\\
reformulation of dynamical Manin--Mumford}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 15, 2026}
\subjclass[2020]{Primary 37P35, Secondary 37P55, 14G40}
\keywords{Preperiodic points, Latt\`es maps, dynamical Manin--Mumford}
\thanks{GPT-6.3 Astra gave the proof. The authors revised and formalized it.}
\begin{document}
\begin{abstract}
We construct an endomorphism $F$ of algebraic degree five on projective four-space and a smooth
quadric surface $Z$, both defined over $\QQ(i)$. The algebraic preperiodic
points of $F$ on $Z$ are Zariski dense. No proper $F$-periodic subvariety
contains $Z$, and $Z$ is wandering under every polarizable endomorphism
commuting with a positive iterate of $F$. The surface $F(Z)$ is
dynamically special in an invariant hyperplane. On this hyperplane
the leading transverse coefficient of $F$ cuts out two planes.
Their forward orbits determine two pencils on which the square of
each such endomorphism acts by iterates of two Latt\`es maps
with a common exponent.
\end{abstract}
\maketitle

\section{The conjecture and the counterexample}\label{sec:intro}

For an endomorphism $F$ of a projective variety $X$, a point or a closed
subvariety is \emph{preperiodic} if its forward orbit is finite, and
\emph{wandering} otherwise. Write $\pre(F)$ for the preperiodic points.
We call $F$ \emph{polarizable} if $F^*\LL\simeq\LL^{\otimes d}$ for
some ample line bundle $\LL$ and integer $d>1$. On $\PP^N$ with $N\ge1$
we use the algebraic degree, defined by $F^*\OO(1)\simeq\OO(\deg F)$.
Since $\mathrm{Pic}(\PP^N)=\ZZ\cdot[\OO(1)]$, polarizability is equivalent
to $\deg F>1$.

Ghioca and Tucker \cite[Definition~1.1 and Conjecture~1.2]{GT} ask whether
a subvariety $Z$ of a smooth projective variety $X$ in characteristic
zero is \emph{dynamically special} whenever $F$ is polarizable and
$Z\cap\pre(F)$ is Zariski dense in $Z$. By definition, $Z$ is dynamically
special if there exist integers $n\ge1$ and $1\le a<b$, a closed
subvariety $Y$ containing $Z$, and a polarizable endomorphism $G$
of $X$ such that
\begin{equation}\label{eq:GT}
 F^n(Y)=Y=G(Y),\qquad (F^nG)|_Y=(GF^n)|_Y,\qquad
 G^a(Z)=G^b(Z).
\end{equation}
The polarizations may differ. In \eqref{eq:GT} we take invariance to
mean equality of closed sets. For irreducible $Y$, forward inclusion
suffices since a polarizable endomorphism is finite and preserves
dimension. For reducible $Y$ the distinction affects the conclusion,
as we show in Section~\ref{sec:scope}. We work over $\CC$ unless
otherwise specified.

\begin{theorem}\label{thm:main}
There exist an endomorphism $F$ of $\PP^4$ of algebraic degree five
and a smooth quadric surface $Z\subset\PP^4$, both defined over
$\QQ(i)$, with the following properties.
\begin{enumerate}
\item The set $Z(\overline{\QQ})\cap\pre(F)$ is Zariski dense in $Z$.
\item If a closed subset $Y$ of $\PP^4$ contains $Z$ and $F^n(Y)=Y$ for some
$n\ge1$, then $Y=\PP^4$.
\item If an endomorphism $G$ of $\PP^4$ of degree greater than one commutes
with $F^n$ for some $n\ge1$, then $Z$ is wandering under $G$.
\end{enumerate}
\end{theorem}

By part~\textup{(2)}, the only possible $Y$ in \eqref{eq:GT} is
$\PP^4$. Part~\textup{(3)} then rules out $G$. This also excludes
a polarizable map defined only on $Y$, as in \cite[Conjecture~1.1]{D}.
In the complex multiplication examples of \cite{GTZ,Paz}, multiplication
by an integer greater than one preserves the diagonal and commutes with
the given isogeny. In our example the corresponding map on an invariant
hyperplane preserves $F(Z)$, while $Z$ itself is not contained in that
hyperplane.

\section{Two maps of the line}\label{sec:line}

Let $E$ be the elliptic curve $v^2=u^3-36u$, with origin at infinity,
and let $\pi:E\to\PP^1$ be the quotient by $\{\pm1\}$ given by $u$.
The automorphism $[i]$ takes $(u,v)$ to $(-u,iv)$. Set
\[
 \eta_+=i,\quad \eta_-=-i,\qquad
 \alpha_j=2+\eta_j,\qquad B_j\pi=\pi[\alpha_j]\quad(j\in\sset).
\]
Here $[2+\eta_j]=[2]+[\eta_j]$ in the endomorphism ring of $E$.
Since $[\alpha_j]$ commutes with $[-1]$, it descends to a Latt\`es
map $B_j$ on the quotient over $\QQ(i)$. Complex conjugation
interchanges the two isogenies, so they have the
same degree. Their composite is $[5]$ of degree $25$. Thus each has
degree five, and taking degrees in $B_j\pi=\pi[\alpha_j]$ gives
$\deg B_j=5$.

Fix coprime homogeneous lifts of $B_j$ by setting
\begin{equation}\label{eq:lifts}
 \begin{aligned}
 P_j(x,y)&=x(x^2+36\eta_j\alpha_j y^2)^2,\\
 Q_j(x,y)&=y(\alpha_j x^2-36\eta_j y^2)^2 .
 \end{aligned}
\end{equation}
To check the formulas, put $d=u^3-36u$ and write
\[
 U=\frac{(u^2+36)^2}{4d},\qquad
 V=\frac{(3u^2-36)(u-U)}{2d}-1.
\]
The double of $(u,v)$ is $(U,vV)$. Adding $(-u,\eta_j v)$ gives
\[
 \frac{d(V-\eta_j)^2}{(U+u)^2}-U+u
   =\frac{u(u^2+36\eta_j\alpha_j)^2}{(\alpha_j u^2-36\eta_j)^2}.
\]
The identity holds in the function field and hence determines the map
everywhere. A common projective zero of the forms in \eqref{eq:lifts}
would have $xy\ne0$ and would give
$x^2/y^2=-36\eta_j\alpha_j=36\eta_j/\alpha_j$, contrary to
$\alpha_j^2\ne-1$.

\begin{lemma}\label{lem:basic}
Every local degree of $B_j$ is at most two. The point $p=[12:1]$
is wandering for each $B_j$.
\end{lemma}
\begin{proof}
Since $[\alpha_j]$ is \'etale, the local degree of $B_j$ at $\pi(R)$ is
$e_\pi([\alpha_j]R)/e_\pi(R)$, which is at most two.
The point $R_0=(12,36)$ lies on $E$ and $u(2R_0)=25/4$.
The Nagell--Lutz theorem gives integral coordinates for every nonzero
rational torsion point of this integral short Weierstrass model.
Thus $2R_0$, and hence $R_0$, has infinite order.
If $B_j^a(p)=B_j^b(p)$ with $a<b$, the fibers of $\pi$ give
$[\alpha_j^b]R_0=\pm[\alpha_j^a]R_0$. The two powers have different
norms, so $[\alpha_j^b\mp\alpha_j^a]$ is a nonzero isogeny. Its
finite kernel cannot contain $R_0$.
\end{proof}

\begin{lemma}\label{lem:curves}
The curves
\[
 \Gamma_m=\{(B_+^m(t),B_-^m(t)):t\in\PP^1\}
             \subset\PP^1\times\PP^1,\qquad m\ge0,
\]
are pairwise distinct.
\end{lemma}
\begin{proof}
Let $A_m$ be the image of $E$ under $R\mapsto
([\alpha_+^m]R,[\alpha_-^m]R)$. The reduced inverse image of $\Gamma_m$
under $\pi\times\pi$ is $A_m\cup([1],[-1])A_m$. Indeed, each fiber
is an orbit under independent changes of sign, and simultaneous negation
preserves $A_m$. At the origin the tangent lines to these two
elliptic subgroups have slopes
$\pm(\alpha_-/\alpha_+)^m$ in the coordinates dual to the invariant
differentials $du/v$ on the two factors. Indeed $[i]^*(du/v)=i\,du/v$.
Equality of two curves would give equality of their sets of slopes.
This would make $\alpha_-/\alpha_+$ a root of unity unless the indices
were equal. The valuations of this quotient at $2+i$ and $2-i$
in $\ZZ[i]$ are $-1$ and $1$, respectively.
\end{proof}

\section{The surface and its forward images}\label{sec:surface}

Use coordinates $[x_+:y_+:x_-:y_-:z]$ on $\PP^4$, write
$\mathbf x_j=(x_j,y_j)$ and set $\ell_j=x_j-12y_j$.
In the following formulas $P_j,Q_j$ are evaluated at $\mathbf x_j$.
Define
\begin{align}
 F&=[P_+:Q_+:P_-:Q_-:z^3(z+\ell_+)(z+\ell_-)],
   \label{eq:F}\\
 W&=\{z=0\},\qquad
 Z=\{z+\ell_+=0,\ x_+y_- -x_-y_+=0\}.
   \label{eq:Z}
\end{align}
The first four forms vanish simultaneously only if both blocks vanish,
in which case the last form is $z^5$. Thus $F$ is a morphism and
$F^*\OO(1)\simeq\OO(5)$. In particular it is finite and surjective.
The surface $Z$ is a smooth Segre quadric in the hyperplane $z+\ell_+=0$, with
parametrization
\begin{equation}\label{eq:segre}
 ([x:y],[a:b])\longmapsto
 [ax:ay:bx:by:-a(x-12y)].
\end{equation}
We have $F(W)=W$ and $F(Z)\subset W$, whereas $Z\not\subset W$.

Set $T=F|_W$. Each coordinate block defines a rational projection
$\rho_j:W\dashrightarrow\PP^1$. On the open set $W^\circ$ where neither
block vanishes, $\rho=(\rho_+,\rho_-)$ is a surjective morphism to
$\PP^1\times\PP^1$. The pairs in \eqref{eq:lifts} have no base points,
so $T^{-1}(W^\circ)=W^\circ$ and
\begin{equation}\label{eq:base}
 \rho_j T=B_j\rho_j.
\end{equation}
The closure of a fiber of $\rho$ is the line joining the two corresponding
points on the coordinate lines in $W$. With fixed representatives of the
two endpoints, $T$ maps this line onto the line over the new base pair by
\begin{equation}\label{eq:power}
 [a:b]\longmapsto[c_+a^5:c_-b^5],\qquad c_+c_-\ne0.
\end{equation}
For fixed $t=[x:y]$ in \eqref{eq:segre}, the first four coordinates
of the image are $a^5(P_+,Q_+)(x,y)$ and $b^5(P_-,Q_-)(x,y)$.
Thus the ruling line maps onto the line over $(B_+(t),B_-(t))$.
Iterating \eqref{eq:power} and taking the union over $t$ gives, for $m\ge1$,
\begin{equation}\label{eq:images}
 S_m:=F^m(Z)=\cl{\{w\in W^\circ:\rho(w)\in\Gamma_m\}}.
\end{equation}
In particular $S_m\cap W^\circ=\rho^{-1}(\Gamma_m)$ in $W^\circ$.

\begin{proposition}\label{prop:dense}
Assertions \textup{(1)} and \textup{(2)} of Theorem~\ref{thm:main} hold.
\end{proposition}
\begin{proof}
Let $L_t$ be the ruling line in \eqref{eq:segre} over $t=\pi(R)$, where
$R\in E(\overline{\QQ})$ is torsion. Both isogenies map the finite
group $E[\ord(R)]$ into itself, so $(B_+^m(t),B_-^m(t))$ is eventually
periodic. Choose $r\ge1$ and $h\ge1$ such that $L=F^r(L_t)\subset W$
satisfies $T^h(L)=L$. In a ratio coordinate $s$ given by algebraic
representatives of the endpoints of $L$, the return map has the form
$s\mapsto cs^D$ with $D=5^h$ and $c\in\overline{\QQ}^{\times}$.
Choose $\lambda\in\overline{\QQ}^\times$ with $\lambda^{D-1}=c$.
The coordinate $\lambda s$ conjugates the return map to the $D$th
power map. All roots of unity are preperiodic for
the latter. Thus $L$ contains infinitely many algebraic points
preperiodic for $T^h$, hence for $F$.

Since $F^r:L_t\to L$ is surjective and defined over $\overline{\QQ}$,
these points lift to infinitely many algebraic preperiodic points on
$L_t$. An infinite subset of $L_t\simeq\PP^1$ is dense. As $R$ varies, the parameters
$t$ form an infinite set, since $|E[N]|=N^2$ and $\pi$ is finite.
They are dense in $\PP^1$, so the corresponding rulings are dense in $Z$.

Each $S_m$ is an irreducible surface by finiteness of $F$. Since
$\rho(S_m\cap W^\circ)=\Gamma_m$ by \eqref{eq:images}, these surfaces
are pairwise distinct by Lemma~\ref{lem:curves}. For every $n\ge1$, the union
of $S_{kn}$ for $k\ge1$ is dense in $W$, since a proper closed subset
of $W$ has only finitely many surface components. If an irreducible
closed set $Y$ contains $Z$ and satisfies $F^n(Y)=Y$, it contains
every $S_{kn}$, hence $W$. As $Z\not\subset W$, the inclusion
$W\subsetneq Y$ forces $\dim Y\ge4$, so $Y=\PP^4$.

If $F^n(Y)=Y$ and $Y$ is reducible, $F^n$ permutes
its irreducible components. Indeed each target component must be the
image of some component, and there are equally many source and target
components. One periodic component contains the irreducible surface $Z$,
so the same conclusion follows.
\end{proof}

\section{Commuting endomorphisms}\label{sec:centralizer}

For $j\in\sset$ and $q=[a:b]\in\PP^1$ put
\[
 D_j(q)=\{b x_j-a y_j=0\}\subset W.
\]
These two pencils of planes satisfy $T(D_j(q))=D_j(B_j(q))$ by
\eqref{eq:base} and finiteness. In particular the two planes cut out by
$\ell_+\ell_-=0$ have infinite forward orbits by Lemma~\ref{lem:basic}.

\begin{lemma}\label{lem:W}
Let $G$ be a nonconstant endomorphism of $\PP^4$ commuting with $F^n$
for some $n\ge1$. Then $G(W)=W$.
\end{lemma}
\begin{proof}
For a finite endomorphism $A$ of $\PP^N$ write $e_A(D)$ for the
ramification index at a prime divisor $D$ over $A(D)$. At a general
point of $D$, a local equation for $A(D)$ pulls back to a unit times
$t^{e_A(D)}$, where $t$ cuts out $D$. Since $D\to A(D)$ is generically
separable in characteristic zero, the Jacobian determinant has order
$e_A(D)-1$ along $D$.

This order can be computed on a homogeneous lift
$\mathbf A=(A_0,\ldots,A_N)$ of degree $a$. In charts $X_0=1$ and
$A_0\ne0$ meeting the generic points, Euler's identity gives
\[
 \det D\mathbf A
 =a A_0^{N+1}\det D(A_1/A_0,\ldots,A_N/A_0),
\]
where the determinant on the right uses $X_1,\ldots,X_N$.
For the lift in \eqref{eq:F} the determinant on the left is
\begin{equation}\label{eq:jac}
 J_+ J_-\, z^2
 \big(5z^2+4(\ell_++\ell_-)z+3\ell_+\ell_-\big),
\end{equation}
where $J_j$ is the binary Jacobian of $(P_j,Q_j)$.
Each $J_j$ is squarefree since its order at $q\in\PP^1$ is
$e_{B_j}(q)-1\le1$ by Lemma~\ref{lem:basic}. The two Jacobians are
coprime since they involve disjoint variables. The quadratic factor
is squarefree since its discriminant in $z$ is
$16\ell_+^2-28\ell_+\ell_-+16\ell_-^2\ne0$. Its leading coefficient is a
nonzero constant, so it has no factor independent of $z$, and $z$ does
not divide it. Hence $W$ is the unique divisor of index three and all
other indices are at most two.

Since $G$ is nonconstant, $G^*\OO(1)$ has positive degree and is
ample. Thus $G$ contracts no curve and is finite and surjective.
Using $F(W)=W$ and multiplicativity of indices in $GF^n=F^nG$ gives
\[
 3^n e_G(W)=e_G(W)e_{F^n}(G(W)).
\]
A product of $n$ indices bounded by three can equal $3^n$ only if its
first factor is three. Thus $G(W)=W$.
\end{proof}

For the rest of this section let $G,n$ be as in Lemma~\ref{lem:W}
and put $h=G|_W$ and $d=\deg G$. Then $h$ is finite and surjective
on $W\simeq\PP^3$, with $h^*\OO(1)\simeq\OO(d)$. Use $\mathbf x$ for all four
coordinates on the affine cone over $W$, and denote homogeneous lifts
of $T$ and $h$ by $\mathbf T$ and $\mathbf h$. We choose $\mathbf T$
as in \eqref{eq:F} and $\mathbf h$ by restriction of a lift of $G$.

\begin{lemma}\label{lem:normal}
For each $i\in\sset$, every irreducible component of $h^{-1}D_i(p)$
is a plane $D_j(q)$ with $B_j^s(q)=p$ for some $s\ge0$.
\end{lemma}
\begin{proof}
For $m\ge1$, the last coordinate of the iterated lift of $F^m$ is
congruent to $z^{3^m}C_m(\mathbf x)$ modulo $z^{3^m+1}$, where
\begin{equation}\label{eq:C}
 C_m=\prod_{r=0}^{m-1}
 \big((\ell_+\ell_-)\circ\mathbf T^r\big)^{3^{m-1-r}}.
\end{equation}
Indeed $C_1=\ell_+\ell_-$ and
$C_{m+1}=C_m^3((\ell_+\ell_-)\circ\mathbf T^m)$.
All components of the zero divisor of $C_m$ are planes $D_j(q)$ with
$B_j^r(q)=p$ for some $0\le r<m$, by factorization of the binary forms.

Put $b=e_G(W)\ge1$. A lift of $G$ has the form
\[
 \big(\mathbf h(\mathbf x)+O(z),\ z^bU(\mathbf x)+O(z^{b+1})\big),
\]
where $U$ is nonzero and homogeneous of degree $d-b$, and $O(z^a)$
denotes a polynomial multiple of $z^a$ in each entry. For any positive
multiple $m$ of $n$, the lifts of $GF^m$ and $F^mG$ differ by a
constant in $\CC^\times$. Indeed, their ratio is a global unit on
$\PP^4$ since the two tuples have the same degree and no base points.
Comparing the coefficients of $z^{b3^m}$ in the last coordinates gives
\begin{equation}\label{eq:normal}
 C_m^b\, (U\circ\mathbf T^m)
  =c_m U^{3^m}\,(C_m\circ\mathbf h),\qquad c_m\in\CC^\times .
\end{equation}
Both $U\circ\mathbf T^m$ and $C_m\circ\mathbf h$ are nonzero since
$T^m$ and $h$ are dominant.

Let $D$ be a component of $h^{-1}D_i(p)$. Finiteness gives $h(D)=D_i(p)$.
The right side of \eqref{eq:normal} vanishes on $D$ for every such $m$,
owing to the factor with $r=0$ in \eqref{eq:C}. But
\[
 h(T^m(D))=T^m(h(D))=D_i(B_i^m(p)).
\]
These planes are pairwise distinct as $m$ runs through the positive
multiples of $n$. Thus the $T^m(D)$ are distinct prime divisors of
$W$, and only finitely many lie in $V(U)$. Choose $m$ with
$T^m(D)\not\subset V(U)$. Then $U\circ\mathbf T^m$ does not vanish
identically on $D$, so \eqref{eq:normal} forces $C_m$ to vanish
on $D$. The factorization in \eqref{eq:C} gives the assertion.
\end{proof}

\begin{proposition}\label{prop:pencil}
If $d>1$, then for some $s\ge1$ we have $d^2=5^s$ and
\[
 \rho_i h^2=B_i^s\rho_i\qquad (i\in\sset)
\]
as rational maps on $W$.
\end{proposition}
\begin{proof}
Fix $i$ and take one component $D_j(q)$ from Lemma~\ref{lem:normal}.
For all $k\ge0$ commutation gives
\begin{equation}\label{eq:orbit}
 h\big(D_j(B_j^{nk}(q))\big)=D_i(B_i^{nk}(p)).
\end{equation}
The parameters on the left are distinct since $q$ eventually maps to
the wandering point $p$ under $B_j$. The ratio $\rho_i h$ is therefore
constant on a dense open subset of each of infinitely many planes of the
$j$-th pencil.

Discard the possible parameter $[1:0]$. On the chart $y_j=1$, put
$x_j=t$ and expand the two forms representing $\rho_i h$ in the
variables of the other block. The matrix of their coefficients has two
rows over $\CC[t]$. By \eqref{eq:orbit} it has rank at most one for
infinitely many $t$, so all its $2\times2$ minors vanish identically.
It has rank one over $\CC(t)$, since $h$ is dominant. Thus the ratio
of the two forms belongs to $\CC(t)$, giving
\begin{equation}\label{eq:factor}
 \rho_i h=R_i\rho_j
\end{equation}
for a nonconstant map $R_i:\PP^1\to\PP^1$, by dominance of
$\rho_i h$. Write $R_i=[M_i:N_i]$ with coprime binary forms. The
$i$-th block of $\mathbf h$ has no common factor, since the inverse
image of the line $x_i=y_i=0$ under the finite map $h$ has codimension
two. The forms $M_i(\mathbf x_j),N_i(\mathbf x_j)$ remain coprime in
the four-variable polynomial ring. By unique factorization,
\[
 \mathbf h_i(\mathbf x)=c_i\big(M_i(\mathbf x_j),N_i(\mathbf x_j)\big),
 \qquad c_i\in\CC^\times .
\]
In particular $\deg R_i=d$, and the $i$-th output block vanishes
exactly when $\mathbf x_j=0$.

Write $j=\sigma(i)$ in \eqref{eq:factor}. If $\sigma(+)=\sigma(-)$,
the image of $\rho h$ would have dimension at most one, contrary to
dominance. Hence $\sigma$ permutes the two indices and
$h^{-1}(W^\circ)=W^\circ$. Since $\sigma^2=1$, we obtain
\[
 \rho_i h^2=A_i\rho_i,\qquad A_i=R_i\circ R_{\sigma(i)},\qquad
 \deg A_i=d^2.
\]

The block formula gives the set-theoretic equality
\[
 (h^2)^{-1}(D_i(p))=\bigcup_{A_i(q)=p}D_i(q).
\]
Choose $q'$ with $A_i(q')=p$. As $G^2$ commutes with $F^n$,
Lemma~\ref{lem:normal} applies to $G^2$. No plane belongs to both
pencils, so $B_i^{s_i}(q')=p$ for some $s_i\ge0$.
Commutation on $W$ gives $A_i B_i^n=B_i^n A_i$, whence
\[
 A_i(B_i^{nk}(q'))=B_i^{nk}(p)=B_i^{s_i}(B_i^{nk}(q'))
       \qquad(k\ge0).
\]
The points $B_i^{nk}(q')$ are pairwise distinct since $p$ is wandering.
Hence $A_i=B_i^{s_i}$ on $\PP^1$. Comparing degrees gives
$5^{s_+}=d^2=5^{s_-}>1$, so $s_+=s_-\ge1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For part~\textup{(3)}, suppose $GF^n=F^nG$ with $\deg G>1$ and $n\ge1$.
Let
$s$ be as in Proposition~\ref{prop:pencil}. On $W^\circ$ the map $h^2$
induces $(B_+^s,B_-^s)$ on the base, taking $\Gamma_m$ onto
$\Gamma_{m+s}$. By \eqref{eq:images}, $G^2$ maps the dense open set
$S_m\cap W^\circ$ into $S_{m+s}$ for each $m\ge1$. Thus
$G^2(S_m)\subseteq S_{m+s}$. Equality follows since the image is
closed of dimension two and $S_{m+s}$ is irreducible. Consequently
\[
 F^n(G^{2k}(Z))=G^{2k}(S_n)=S_{n+ks}\qquad(k\ge0).
\]
The surfaces on the right are pairwise distinct, so $Z$ is wandering
under $G$.
\end{proof}

\section{Specialness before and after one iterate}\label{sec:scope}

To show that $S_1$ is dynamically special, we construct an endomorphism
of $\PP^4$ satisfying \eqref{eq:GT} for $S_1$ with $Y=W$.
Let $B_0$ be the degree-four map on $\PP^1$ induced by $[2]$ on $E$.
It commutes with each $B_j$. For each block we
choose a homogeneous lift $\mathbf A_j$ of $B_0$ commuting exactly with
$\mathbf B_j=(P_j,Q_j)$. For an arbitrary initial lift, the two
compositions lift the same map $B_0B_j=B_jB_0$, so
$\mathbf A_j\mathbf B_j=c\,\mathbf B_j\mathbf A_j$ for some $c\in\CC^\times$.
Replacing $\mathbf A_j$ by $\lambda\mathbf A_j$ multiplies the two
compositions by $\lambda$ and $\lambda^5$, respectively, so it suffices
to choose $\lambda^4=c$. Define $G_0$ by
\[
 [\mathbf x_+:\mathbf x_-:z]\longmapsto
 [\mathbf A_+(\mathbf x_+):\mathbf A_-(\mathbf x_-):z^4].
\]
The only point where both blocks vanish has $z\ne0$, so $G_0$ is
a morphism of algebraic degree four. The block identities give
$G_0(W)=W$ and $(G_0F)|_W=(FG_0)|_W$. Since $B_0$ is surjective and
commutes with both $B_j$, the map $(B_0,B_0)$ sends $\Gamma_1$
onto itself. By \eqref{eq:images} and finiteness, $G_0(S_1)=S_1$.
Thus $S_1$ is dynamically special. The inverse image $F^{-1}(S_1)$
contains $Z$ and has dimension two since $F$ is finite, so $Z$ is
an irreducible component.

\begin{corollary}\label{cor:DM}
Over a point, the relative special dimension of $Z$ in the sense of
DeMarco and Mavraki is $r_{F,Z}=3$. Thus $Z$ is a counterexample to
Conjecture~1.3 and to the implication \textup{(1)}$\Rightarrow$\textup{(2)}
of Conjecture~1.1 in \cite[pp.~306--308]{DM}.
\end{corollary}
\begin{proof}
For a point as base, $r_{F,Z}$ is the minimum dimension of an
irreducible $F$-special subvariety containing $Z$. In the definition
of \cite[p.~306]{DM} the auxiliary polarizable map may be defined
on a subvariety $Y$ with $F^n(Y)=Y$ for some $n\ge1$. If $Z$ were
special, part~\textup{(2)} of Theorem~\ref{thm:main} would force
$Y=\PP^4$, and part~\textup{(3)} would rule out the auxiliary map.
Since the only irreducible surface containing $Z$ is $Z$ itself,
$r_{F,Z}\ge3$. Conversely, the hyperplane $H=\{z+\ell_+=0\}$ contains
$Z$ and maps onto $W$ by finiteness of $F$. Thus $H$ is preperiodic
for $F$, hence special with $Y=\PP^4$ and auxiliary map $F$.
This gives $r_{F,Z}=3$.

By part~\textup{(1)} of Theorem~\ref{thm:main}, preperiodic points
are Zariski dense in $Z$. The least codimension of $Z$ in a special
subvariety is $r_{F,Z}-\dim Z=1$, whereas Conjecture~1.3 requires
codimension zero over a point.

For Conjecture~1.1, the Green current
$\widehat T_F$ has continuous local potentials and $[Z]$ has bidegree
$(2,2)$. Hence
\[
 \widehat T_F^{\wedge r_{F,Z}}\wedge[Z]
 =\widehat T_F^{\wedge 3}\wedge[Z]=0,
\]
since the product has bidegree $(5,5)$ on $\PP^4$.
This is the vanishing in \cite[Section~3.1]{DM} for $r_{F,Z}>\dim Z$.
\end{proof}

\subsection*{Forward invariance of a reducible closed set}
Suppose one allows reducible closed sets and replaces the two
invariance equalities in \eqref{eq:GT} by forward inclusions.
Take $Y'=Z\cup W$ and replace the last coordinate $z^4$ of $G_0$
by $z^3(z+\ell_+)$. The resulting map $G'$ is again a morphism
of algebraic degree four, since its last coordinate is $z^4$ when
both blocks vanish. We have
\[
 F(Y')=G'(Y')=W\subsetneq Y',\qquad (FG')|_{Y'}=(G'F)|_{Y'}.
\]
Indeed, both compositions have last coordinate zero on $Y'$, and
their first four coordinates agree by the block identities.
Let $Q\subset W$ be the quadric $x_+y_--x_-y_+=0$ over the diagonal
$\Gamma_0$. The two blocks of $G'$ induce the same map $B_0$, so
$G'(Z)$ and $G'(Q)$ lie in $Q$. Both images are closed surfaces by
finiteness. Since $Q$ is irreducible, $G'(Z)=Q=G'(Q)$, as required
for the weaker condition.

\end{document}